\pdfoutput=1
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,microtype,booktabs,graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[margin=26mm]{geometry}
\usepackage[hidelinks,pdfauthor={Jason Davies},pdftitle={Zarankiewicz numbers near projective planes and bipartite Ramsey bounds for C₄}]{hyperref}
\newcommand{\PG}{\mathrm{PG}}
\allowdisplaybreaks[1]
\newcommand{\gap}{\Delta}
\title{Zarankiewicz numbers near projective planes\\[3pt] and bipartite Ramsey bounds for \boldmath$C_4$}
\author{Jason Davies\thanks{\href{mailto:jason@jasondavies.com}{\nolinkurl{jason@jasondavies.com}}}}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
  {\LARGE\bfseries\@title\par}
  \vspace{5pt}
  {\large\@author\par}
  \end{center}}
\makeatother
\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\clubpenalty=10000
\widowpenalty=10000
\maketitle
\begin{abstract}
Let $z(n)$ be the maximum number of marks in a rectangle-free square of
side $n$, and put $N=q^2+q+1$. For every prime power $q$ we prove
$z(N-4)=q^3+2q^2-6q+2$, resolving Conjecture~5 of Dybizbański,
Dzido and Radziszowski. Every extremiser completes uniquely to a
projective plane. We also determine $z(N-5)$ and $z(N-6)$
for $q\ge4$, and characterise equality in a family of bounds obtained
by deleting subplanes. At $q=7$ there are exactly two extremisers of
side $50$ up to row and column permutations. Neither completes to a plane.
For every integer $q\ge7$ we obtain the bipartite Ramsey bound
\[
 b_q(2)\le q^2+q-\left\lfloor q^{2/3}-\tfrac13q^{1/3}\right\rfloor .
\]
The leading coefficient of the saving is optimal for the colour-class test $qz(n)<n^2$.
\end{abstract}

\section{The deletion problem}
Write $z(n)=z(n,n;2,2)$ for the maximum number of marks in a rectangle-free
$n\times n$ array, equivalently the maximum size of a $C_4$-free subgraph of $K_{n,n}$.

A projective plane of order $q$ has $N=q^2+q+1$ points and as many lines, with $q+1$
incidences per point or line. Two points determine one line, so its incidence
matrix is rectangle-free. It attains $z(N)=(q+1)N$ \cite[Theorem~3.1]{DHS}.
Deleting $r$ points and $r$ lines with $e$ mutual incidences leaves
$(q+1)(N-2r)+e$ marks. When is this optimal, and can we recover the plane?

For prime powers $q$, Dybizbański, Dzido and Radziszowski
\cite[Theorems 2--4]{DDR} proved optimality with $e=z(r)$ for
$r=1,2,3$. Their Conjecture~5 asks for $r=4$.

\textbf{Theorem 1.}
\emph{Let $q$ be an integer and $N=q^2+q+1$. In each range below,}
\[
 z(N-r)\le U_r(q):=(q+1)(N-2r)+z(r).
\]
\begin{center}
\begin{tabular}{cccl}
\toprule
$r$ & Range & $z(r)$ & $U_r(q)$\\
\midrule
4 & $q\ge2$ & 9  & $q^3+2q^2-6q+2$\\
5 & $q\ge2$ & 12 & $q^3+2q^2-8q+3$\\
6 & $q\ge4$ & 16 & $q^3+2q^2-10q+5$\\
7 & $q\ge4$ & 21 & $q^3+2q^2-12q+8$\\
\bottomrule
\end{tabular}
\end{center}
\emph{In the indicated ranges, if a plane of order $q$ exists, equality
holds for $r=4,5,6$ and $U_7(q)-1\le z(N-7)\le U_7(q)$. The upper
value for $r=7$ is attained if some such plane contains a Fano subplane.
This includes powers of two and squares of odd prime powers.}

The values $z(r)$ are classical \cite[Table~1]{DDR}. For $q=7$ we obtain
(see Section~\ref{sevenproof} for $z(50)$)
\[
 z(53)=401,\quad z(52)=388,\quad z(51)=376,\quad z(50)=365.
\]

Seven rectangle-free classes cover at most $7\cdot401=2807$ of the $2809$ cells at side $53$.

We count how often rows with at least $q+1$ marks meet other rows and how often
they meet one another. These counts yield the Ramsey bound (Theorem~4 and
Corollary~6) and help recover the plane at equality (Theorem~5).

\section{Two counts and an equality test}\label{counts}
A row and a column are incident if their cell is marked. Two rows
\emph{meet} if they share a marked column and \emph{miss} otherwise.
Use the dual terminology for columns.

Take integers $q\ge2$, $r\ge0$, $w$. Let a rectangle-free square of side $n=N-r$ have at least
\[
 qn+a=(q+1)(N-2r)+w,\qquad a=n-r(q+1)+w>0
\]
marks. Call a row or column \emph{heavy} if its degree is at least
$q+1$, and \emph{light} otherwise. Let $h,k$ be the numbers of heavy
rows and columns, $H,K$ their respective totals of marks, and $X$
the number of marks common to the two totals. Transpose so that
$h\ge k$. Both are positive and
\begin{equation}
 H\ge\max\{(q+1)h,qh+a\},\qquad K\ge\max\{(q+1)k,qk+a\}.
 \label{totals}
\end{equation}

\textit{The overlap.}
Write $d_j$ for the degree of column $j$ and $x_j$ for the number of its
marks in heavy rows. Each heavy row meets at most $n-1$ other rows,
so
\[
 (n-1)h\ge\sum_j x_j(d_j-1)\ge(q-1)H+X-(q-1)(K-qk-a).
\]
Indeed each heavy column contributes at least $x_j$ above the baseline
$(q-1)x_j$. When $d_j<q$, the shortfall is $x_j(q-d_j)$ with
$x_j\le q-1$. Their total deficiency is at most $K-qk-a$.
Adding the transpose cancels $H,K$ and gives
\begin{equation}
 X\le \gamma(h+k)-(q-1)a,\qquad \gamma=q-r/2. \label{overlap}
\end{equation}

\textit{Pairs of heavy rows.}
Each ordered pair occurs in at most one column. For integers $x,j$,
\begin{equation}
 x(x-1)=2jx-j(j+1)+(j-x)(j-x+1)\ge2jx-j(j+1). \label{integer}
\end{equation}
We may vary $j$ by column. A common $j\ge0$ on any $m\le h$ heavy rows gives
\begin{equation}
 m(m-1)\ge2j(q+1)m-nj(j+1). \label{cut}
\end{equation}
In particular $h<(q-1)^2$ for $r\ge4$, $q\ge3$. Otherwise taking
$m=(q-1)^2$ and $j=q-2$ makes the right side too large by
$(r-3)(q-1)(q-2)$.

\textit{Keeping the remainder.}
Put $R=q+1-r$ and choose an integer $s\ge1$ with $0\le L=R+s\le\gamma$.
Taking $j=L$ in \eqref{integer} gives a positive total remainder on heavy columns
whenever their average $X/k$ falls below $L$. Write $u=h-a$, $D=sh-(q-1)u$. By \eqref{overlap},
\[
 S=\sum_{j\ {\rm heavy}}(L-x_j)=Lk-X\ge D+(\gamma-L)(h-k).
\]
For $D\ge0$ these remainders sum to at least $S+S^2/k\ge D+D^2/h$
by Cauchy--Schwarz. Thus
\[
 0\ge2LH-nL(L+1)+D+D^2/h-h(h-1).
\]
Substituting \eqref{totals} and expanding about $h=a$ gives
\begin{equation}
 0\ge B+Cu+2L\max(0,-u)+\left(\frac{(q-1)^2}{h}-1\right)u^2,
 \label{certificate}
\end{equation}
where
\[
 \begin{aligned}
 B&=2L(q+1)a-nL(L+1)+s(s+1)a-a(a-1),\\
 C&=q+2r+s^2+5s+2-2w .
 \end{aligned}
\]

\textbf{Lemma 2.}
\emph{Let $r\ge4$, $q\ge3$, $0<L\le \gamma$, $B\ge0$ and $0\le C\le2L$.
Then the array has exactly $qn+a$ marks, $B=0$, $h=k=a$ and every
degree is $q$ or $q+1$. In a heavy column
$x_j=R$, and in a light column $x_j\in\{L,L+1\}$. The dual conclusions hold.}

\newpage
\emph{Proof.}
If $D\ge0$, all terms in \eqref{certificate} are nonnegative after
combining the linear terms. Hence $B=u=0$. Since $D=sa>0$, equality
in $S^2/k\ge D^2/h$ forces $k=h$ and $S=D$. Equality in Cauchy--Schwarz
gives $L-x_j=s$ on heavy columns. The discarded remainders vanish on
light columns. Also $H=(q+1)a$ since $L>0$, so the heavy rows have
degree $q+1$. The light rows must all have degree $q$ to reach $qn+a$.
Now transpose.

To exclude $D<0$, put $\delta=q-1-s\ge L$. First $s\le2L$, since
otherwise
\[
 C=2L(q+1)-(2s+1)\delta+1-s^2-2a
 \le -(s+2)\delta+s-1-2a<0.
\]
Also $a\ge\delta$. Otherwise $a\le q-s-2$ and $n=q^2+L-s$ give
\[
 B\le 2L(q+s+2)(q-s-2)-2L(q^2-s)<0.
\]
If $D<0$, let $p$ be the first integer above $a$ with
$D_p=sp-(q-1)(p-a)<0$. Then $p\le h$ and
$-p<-\delta\le D_p<0$, so $D_p+D_p^2/p\le0$.
Adding this nonpositive quantity to the right side of \eqref{cut}
with $m=p$, $j=L$ gives \eqref{certificate} with $h=p$ and $u=p-a$.
Its right side is strictly positive. \hfill$\square$

\section{Proof of Theorem 1}\label{small}
We use $z(3)=6$, $z(2)=3$ for $q=2$ and $z(15)=61$, $z(14)=56$
for $q=4$, $r=6,7$ \cite[Table~1]{DDR}. Lean checks these cases independently.

\textit{Four deletions.}
For $q\ge3$, take $w=9$ and $s=1$. Then $a=(q-1)(q-2)$, $L=C=q-2$
and $B=0$. Since $D=(q-2)((q-1)^2-h)>0$, \eqref{certificate} gives
\[
 0\ge(q-2)|u|+\left(\frac{(q-1)^2}{h}-1\right)u^2.
\]
Thus $u=0$. Lemma~2 gives exactly $qn+a=U_4(q)$ marks and the degrees at equality.

\textit{Five to seven deletions.}
Take $w=z(r)+1$. For $u\le0$ use \eqref{certificate}
with the following parameters. Here $D>0$ and $2L-C>0$, so $B>0$
gives a contradiction. The final two columns give the choice of $j$
in \eqref{cut} and the excess of its right side at $m=a+2q-4$.
\begin{center}
\begin{tabular}{ccccccc}
\toprule
$r$ & $a$ & $L$ & $B$ & $2L-C$ & $j$ & Excess\\
\midrule
5 & $(q-2)^2$ & $q-3$ & $2(q-2)$ & $q+2$ & $q-2$ & $2(q-2)^2$\\
6 & $(q-2)(q-3)$ & $q-4$ & $2(q-3)$ & $q+6$ & $q-3$ & $2(q-2)(q-4)$\\
7 & $(q-3)^2$ & $q-4$ & $6(q-3)$ & $q+6$ & $q-3$ & $4q-14$\\
\bottomrule
\end{tabular}
\end{center}
Thus $1\le u\le v=2q-5$. Using \eqref{integer} with $b$ in heavy columns and $L$ in light columns gives
\[
 h(h-1)\ge2bX-kb(b+1)+2L(H-X)-(n-k)L(L+1).
\]
When $b\le L$, $L\ge0$ and $b+L+1\le2\gamma$, insert \eqref{overlap}.
The coefficient of $k$ becomes $(L-b)(L+b+1-2\gamma)\le0$.
Replace $k$ by $h$ and $H$ by $(q+1)h$. With $X_0=Rh+(q-1)u$ this gives
\[
 0\ge F=2bX_0-hb(b+1)+2L((q+1)h-X_0)-(n-h)L(L+1)-h(h-1).
\]
In each range $F>0$. Where we use concavity we give both endpoint values.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{cccll}
\toprule
$r$ & $u$ & $(b,L)$ & $F$ & Endpoints\\
\midrule
5 & $[1,v]$ & $(R,q-2)$ & $2+(u-1)(2q-2-u)$ & \\
6 & $[1,q-3]$ & $(R,q-3)$ & $u(2q-7-u)$ & \\
6 & $[q-2,v]$ & $(R+1,q-3)$ & $(4q-11)u-u^2-2a$ & $a,\ 2(q-3)^2$\\
7 & $[1,q-4]$ & $(R,q-4)$ & $6q-18+(2q-15)u-u^2$ & $8q-34,\ q^2-9q+26$\\
7 & $q-3$ & $(R+1,q-4)$ & $(q-3)(q-4)$ & \\
7 & $[q-2,v]$ & $(R+1,q-3)$ & $(4q-9)u-u^2-2q(q-3)$ & $q^2-7q+14,\ 2a+2$\\
\bottomrule
\end{tabular}
\end{center}
\subsection{Constructions and the Fano obstruction}\label{geometry}
It remains to exhibit the incidences among the deleted points and lines.

\textbf{Four and five deletions.}
Choose $r-1$ points on a line and one point off it. Delete these points,
the line, and the $r-1$ lines joining the last point to the others. The
deleted configuration has $3(r-1)$ incidences, as required. This is the
construction of Cheng et al.\ \cite[Theorem~4.1]{Cheng}, also given for
$r=4$ by Dybizbański, Dzido and Radziszowski \cite[Theorem~2]{DDR}.
For $r=5$, $q=2$ use $z(2)=3$ directly.

\textbf{Six deletions.}
Take four lines with no three concurrent. Label them in cyclic order
$AC,CB,BO,OA$ as in Figure~\ref{fig:fano}. Their six intersections
are $A,B,C,O$ and
$X=BC\cap AO$, $Y=AC\cap BO$. The three diagonals $AB,CO,XY$
join pairs of opposite vertices. Each contains just two of the six
vertices, since any other vertex shares an original line with one of
the pair. Delete the six vertices, the four lines and the diagonals
$AB,CO$. This gives $4\cdot3+2\cdot2=16$ mutual incidences.

\textbf{Seven deletions.}
Also delete $XY$ and $Z=AB\cap CO$. The point $Z$ lies on none of
the four original lines, since $AB$ and $CO$ meet each of them at
distinct vertices. Counting $X,Y$ on $XY$ and $Z$ on $AB,CO$ brings
the total to 20. The only possible further incidence is $Z\in XY$.

In the Desarguesian plane $\PG(2,q)$ take $A,B,C$ as the coordinate
points. Since no three of $A,B,C,O$ are collinear, we may rescale the
coordinates to put $O=(1,1,1)$. Then
\[
 X=(0,1,1),\qquad Y=(1,0,1),\qquad Z=(1,1,0).
\]
The line $XY$ has equation $x+y-z=0$, so it contains $Z$ precisely
in characteristic two.

\begin{figure}[!htb]
\centering
\includegraphics[width=\linewidth]{figures/fano.pdf}
\caption{Seven deletions in $\PG(2,q)$. The lines $AO,BO,CO$ appear as
$AX,BY,CZ$ in the matrices. Only labelled points count. The circle on
the right represents $XY$. The matrices differ only at $(Z,XY)$.}
\label{fig:fano}
\end{figure}

Deleting any Fano subplane gives 21 incidences. For any odd prime power $t$, the Hall plane
of order $t^2$ contains a Fano subplane by a theorem of H.~Neumann
\cite{Neumann,RR}. This proves the remaining equality assertion of
Theorem~1. \hfill$\square$

\begin{samepage}
No choice of seven points and seven lines in $\PG(2,q)$ gives 21
incidences in odd characteristic. At 21 incidences the pair bound
$\sum_i d_i(d_i-1)\le42$ forces degree three throughout, with every
pair covered. In this Fano plane, take the four lines missing a fixed
point. No three concur, since every other point lies on just two of
them. The remaining lines join opposite vertices and concur at the
fixed point, contrary to the coordinate calculation.
\par
\end{samepage}

For $q=5$ Afzaly and McKay obtained $z(24)=122$ \cite[Table~3]{CRWR}.
For $q=9$ the Hall plane gives $z(84)=791$, one more than deletion
in $\PG(2,9)$ can achieve.

\section{Explicit bounds for fixed deletion sizes}\label{variable}
For $r\ge4$ define
\[
 P(r)=\min_{j\ge1,\ j\in\mathbb Z}
 \left\lfloor\frac{r(r-1)}{2j}+\frac{r(j+1)}2\right\rfloor .
\]
This is Roman's bound for $z(r)$, obtained by summing
\eqref{integer} over the $r$ columns and optimising over $j$
(see \cite[Theorem~3.5]{DHS}). Lemma~2 gives the same
bound on the excess over $(q+1)(N-2r)$. The argument gives explicit thresholds by
testing the signs of two linear functions of $q$.

\textbf{Corollary 3.}
\emph{For each fixed $r\ge4$ and all sufficiently large integers $q$,}
\[
 z(N-r)\le(q+1)(N-2r)+P(r).
\]

\emph{Proof.}
Take $j$ minimising the expression before rounding, with ties broken
towards the smaller integer. The consecutive differences have the sign
of $j(j+1)-(r-1)$, so $j$ is the least positive integer with
$j(j+1)\ge r-1$. In particular $2\le j\le\lfloor r/2\rfloor$.
Set $s=j-1$ and $w=P(r)+1$ in Lemma~2. Then $L\le \gamma$ and the
other range conditions hold for large $q$. The polynomial $B$ is
affine in $q$, with coefficient
\[
 2(s+1)w-r(r+s^2+3s+1)
 =2j\left(w-\frac{r(r-1)}{2j}-\frac{r(j+1)}{2}\right)>0 .
\]
Thus $B>0$ eventually, contradicting Lemma~2.
\hfill$\square$

\textbf{Three further exact families.}
Sometimes the constant term of $B$ permits a sharper result. With $s=2$
the following substitutions satisfy Lemma~2.
\begin{center}
\begin{tabular}{ccccc}
\toprule
$r$ & $w$ & $B$ & $C$ & Range\\
\midrule
8  & 26 & $4q-14$ & $q-20$ & $q\ge20$\\
9  & 30 & 6  & $q-26$ & $q\ge26$\\
10 & 35 & 10 & $q-34$ & $q\ge34$\\
11 & 41 & $4q-20$ & $q-44$ & $q\ge44$\\
12 & 46 & 10 & $q-52$ & $q\ge52$\\
\bottomrule
\end{tabular}
\end{center}
For $r=8,11$ this gives $z(N-r)\le U_r(q)+1$. For $r=9,10,12$
we have $w-1=z(r)$ \cite[Table~1]{DDR}, giving
$z(N-r)\le U_r(q)$. These last three bounds are
attained whenever a plane of order $q$ contains a subplane of order
three. Indeed, inside that subplane of 13 points and 13 lines, first
remove four, three or one point--line pairs, respectively. For four use
the configuration with nine incidences from Section~\ref{geometry}, for
three use a triangle and its sides, and for one use an incident pair.
The remaining $r$ points and $r$ lines have $52-8(13-r)+e$ incidences,
where $e=9,6,1$, respectively. Deleting these remaining sets from the
ambient plane proves equality. In particular this works for $q=3^i$
in the indicated ranges, using the prime subfield.

\newpage
\section{A uniform deletion bound}\label{uniform}
The integer pair bound $P(r)$ in Corollary~3 is useful for fixed $r$.
We now give an explicit range for a bound that allows $r$ to grow with $q$.
Put
\[
 s=\frac{\sqrt{4r-3}-1}{2},\qquad r=s^2+s+1,\qquad w=W(r)=r(s+1).
\]
Here $s$ is real. The classical pair bound of Reiman gives $z(r)\le w$
\cite[Theorem~3.1]{DHS}. Indeed $e$ marks in a rectangle-free square of
side $r$ give $e^2/r-e\le r(r-1)$ by counting ordered pairs.

\textbf{Theorem 4.} \emph{For integers $r\ge10$ and $q\ge s(s+1)^2$,}
\begin{equation}
 z(N-r)\le(q+1)(N-2r)+\lfloor w\rfloor. \label{main}
\end{equation}
\emph{Attaining the unrounded bound forces $s$ to be an integer.
On each side there are then $(q-s)(q-s^2)$ vertices of degree $q+1$
and the rest have degree $q$, with block degrees as in \eqref{blockdegrees}.}

We first bound how far the heavy row and column counts can lie from
$a=(q-s)(q-s^2)$. We then expand both pair counts about the degrees
suggested by deleting a subplane. The key observation is that a heavy
row meeting too many heavy columns must meet columns of degree below $q$.
We use these columns to control row deviations and vice versa, forcing
all deviations to vanish.

\emph{Proof.} \textit{Degrees and overlap.}
Set $n=N-r$, $R=q+1-r$ and
\[
 a=n-r(q+1)+w=(q-s)(q-s^2).
\]
Suppose there are at least $qn+a=(q+1)(N-2r)+w$ marks.
Use $h,k,H,K,X$ as in Section~\ref{counts}, without assuming $h\ge k$. Write
$h=a+u$, $k=a+v$, $H=(q+1)h+P$, $K=(q+1)k+Q$,
$t_+=\max(t,0)$ and $t_-=(-t)_+$.

Column $j$ has degree $d_j$, meets $x_j$ heavy rows and has deficiency
$\delta_j=(q-d_j)_+$. Use primed variables on rows. Put
\[
 D_C=\sum_j\delta_j,\quad E_C=\sum_j(q-x_j)\delta_j,
 \qquad D_R=\sum_i\delta'_i,\quad E_R=\sum_i(q-x'_i)\delta'_i.
\]
Then $E_C\ge D_C$, $E_R\ge D_R$. Counting marks gives
$D_C\le v+Q$, $D_R\le u+P$, so $P\ge u_-$, $Q\ge v_-$.
For each heavy row $i$ let $Y_i=\sum_{j\sim i}\delta_j$, summing over
its marks. Counting other rows met by $i$ gives
\[
 n-1\ge\sum_{j\sim i}(d_j-1)\ge(q-1)d'_i+x'_i-Y_i,
 \qquad Y_i\ge(x'_i-R)_+ .
\]
Summing over heavy rows gives $(n-1)h\ge(q-1)H+X-qD_C+E_C$.
Add the transpose and use $D_C+D_R\le u+v+P+Q$ to get
\begin{equation}
 X_0=(q-r/2)(h+k)-(q-1)a,\qquad
 2\gap:=2(X_0-X)\ge E_C+E_R-D_C-D_R\ge0. \label{ov}
\end{equation}

\subsection*{Locating the heavy counts}
We first show that
\begin{equation}
 -2sq\le u,v\le sq,\qquad h,k\le q^2. \label{range}
\end{equation}
Counting ordered pairs among the heavy rows and applying Cauchy--Schwarz
gives $H^2-nH\le nh(h-1)$. Consequently, with $h_0=nq/(q+r)$,
\begin{equation}
 P^2+(2(q+1)h-n)P\le(q+r)h(h_0-h),\qquad
 h_0-a=\frac{s^2r(q-s)}{q+r}\le sq. \label{rangeproof}
\end{equation}
Thus $h\le h_0$ (otherwise the left side is nonnegative and the right
side negative), and likewise $k\le h_0$. This proves the upper bounds
since $a+sq<q^2$.

Since $s\ge5/2$ and $q\ge s(s+1)^2>sr$, we have
$(s+1)r\le q+s+1$ and $n=(q-s)(q+s+1)$. Thus
$n-a=(q-s)r\le n/(s+1)$ and $a\ge5n/7$. Also
$h_0-a\le s^2 n/((s+2)q)$ by $(s+2)qr\le(q+r)(q+s+1)$.
By \eqref{ov} and $k\le h_0$,
\[
 h\ge\frac{(r-2)a}{2q-r}-(h_0-a)
 \ge\frac nq\left(\frac{5(r-2)}{14}-\frac{s^2}{s+2}\right)\ge\frac nq .
\]
Indeed the bracket exceeds one at $s=5/2$ and increases thereafter
since $5(2s+1)/14>1$ and the derivative of $s^2/(s+2)$ is below one.
If $u<0$, use $P\ge a-h$ in \eqref{rangeproof}, whose left side is
increasing in $P\ge0$ now that $h\ge n/q$. Rearranging gives
\[
 \left(q+1-r-\frac{n-a}{h}\right)(-u)\le(q+r)(h_0-a)=s^2r(q-s).
\]
Since $r-1\le q/(s+1)$, the factor on the left is at least $q(s-1)/(s+1)$.
Thus $-u\le s^2r(s+1)/(s-1)\le2sq$ by $r\le2(s^2-1)$.
Transposing proves \eqref{range}.

\subsection*{The two pair counts}
To motivate the centres, imagine deleting a subplane of order $s$.
A line disjoint from it meets the $r$ deleted lines in distinct points.
A surviving line through a deleted point meets the other $r-(s+1)=s^2$
deleted lines in distinct retained points. Thus a heavy column meets
$R$ heavy rows and a light one meets $R+s$. We shift both centres
by $u/q$ to allow for the change in $h$.
For $t=u,v$ put $b_t=R+t/q$ and $L_t=b_t+s=q-s^2+t/q$. Define
\[
 J_C=\sum_{j\ {\rm heavy}}(x_j-b_u)^2,\qquad
 I_C=\sum_{j\ {\rm light}}(x_j-L_u)^2
\]
and define $J_R,I_R$ on rows with $v$ in place of $u$. Expand
$\sum_j x_j(x_j-1)\le h(h-1)$ about these two centres.
Using $\sum_j x_j=H$ and $\sum_{j\ {\rm heavy}}x_j=X$ gives
\begin{align}
 0&\ge F_u+(2L_u-1)P+2s\gap+J_C+I_C, \label{pairs}\\
 F_u&=(2L_u-1)(q+1)h-nL_u^2-h(h-1)-2sX_0+(2sb_u+s^2)k. \notag
\end{align}
For $F_v$ interchange $h,k$ and $u,v$. Direct expansion gives
\begin{equation}
 F_u+F_v=A(u+v)+\frac{q+r-1}{q^2}(u^2+v^2)+\frac{4s}{q}uv,
 \qquad A=q-2sr+s^2+4s. \label{exp}
\end{equation}
The linear term can be negative. We pair $J_R$ with $I_C$ and
$J_C$ with $I_R$, using \eqref{ov} on part of the overlap term. Write
$\ell=s-1$. In the sum of \eqref{pairs} and its transpose we have
\[
 4s\gap\ge 4\gap+2\ell(E_C+E_R)-2\ell(D_C+D_R).
\]

\subsection*{Using deficient columns to bound row deviations}
Put $B=(1-1/s)(s^3-s)$. We claim that
\begin{equation}
 J_R+I_C+2\ell E_C+2\gap
 \ge Bv_+-\frac{2\ell}{q}u_+v_+-(s+r-2)u_- . \label{key}
\end{equation}
For $v\le0$ the right side is nonpositive. Suppose $v>0$ and put
\[
 m=v/q\in(0,s],\qquad p=q-L_u=s^2-u/q\in[s^2-s,s^2+2s].
\]
For a light column $j$ put $z_j=q-x_j\ge0$ and
$C_j=(p-z_j)^2+2\ell z_j\delta_j$. Then
$\sum_{j\ {\rm light}} C_j=I_C+2\ell E_C$.

Fix a heavy row $i$. Put $y=x'_i-R$ and let $S_i$ be the set of light
columns meeting $i$. If $S_i$ is nonempty, take $z=\min_{j\in S_i}z_j$.
Retain the square from a minimising column and bound every other
$z_j$ below by $z$. Since $Y_i=\sum_{j\in S_i}\delta_j\ge y$,
\[
 \sum_{j\in S_i}C_j\ge (p-z)^2+2\ell zY_i
 \ge 2\ell py-\ell^2y^2+(z-p+\ell y)^2 .
\]
For $S_i$ empty the same inequality holds with $z=p$, since then
$Y_i=0$. Adding $q(y-m)^2$ and dropping the square gives
\[
 q(y-m)^2+\sum_{j\in S_i} C_j
 \ge 2\ell pm-\ell^2m^2+2\ell(p-\ell m)(y-m),
\]
where the omitted quadratic term is $(q-\ell^2)(y-m)^2\ge0$.
Each light column meets at most $q$ heavy rows. Sum over heavy rows
and divide by $q$ to obtain
\begin{equation}
 J_R+I_C+2\ell E_C\ge h(2\ell pm-\ell^2m^2)/q+\lambda(X-hb_v),
 \qquad \lambda=\frac{2\ell(p-\ell m)}q. \label{charge}
\end{equation}
Here $0\le\lambda\le2$, since $p\ge s^2-s\ge \ell m$ and
$\ell(s^2+2s)\le q$. Also
\[
 X_0-hb_v=(r/2-1)(u+v)+(2r-1-w-u)v/q\ge-(r/2-1)u_-,
\]
since $u/q\le s$, $w/q\le1+1/(s(s+1))\le8/7$ and $r/2-1\ge s+8/7$. Adding $2\gap$
therefore bounds the left side of \eqref{key} below by
$h(2\ell pm-\ell^2m^2)/q-(r-2)u_-$. Finally
\begin{align*}
 h(2\ell pm-\ell^2m^2)/q
 &=\frac{hv}{q^2}\left(2\ell s^2-2\ell u/q-\ell^2 v/q\right)\\
 &\ge\frac{hv}{q^2}(s^3-s)-2\ell u_+v/q\\
 &\ge Bv-su_--2\ell u_+v/q .
\end{align*}
Here $v\le sq$, $h\le q^2$, $h\ge a-u_-\ge(1-1/s)q^2-u_-$
and $(s^3-s)v/q^2\le s$. This proves \eqref{key}.

\subsection*{Conclusion and equality}
Add \eqref{pairs} to its transpose. Use \eqref{exp}, the estimate for $4s\gap$, \eqref{key} in both directions and $D_C+D_R\le u+v+P+Q$.
By \eqref{range},
\[
 (4suv-4\ell u_+v_+)/q\ge-4s^2(u_-+v_-).
\]
Dropping the nonnegative diagonal quadratic terms gives
$0\ge T(u,P)+T(v,Q)$, where
\[
 T(t,e)=(A-2\ell)t+(2L_t-1-2\ell)e+Bt_+-(4s^2+s+r-2)t_- .
\]
Since $L_t\ge q-s^2-2s$, the coefficient of $e$ is positive.
Substitute $e\ge t_-$ and simplify to find
\[
 T(t,e)\ge(q-w+s+4)t_+ + (q+2s^3-6s^2-8s)t_- .
\]
The first coefficient is at least $3$ and the second is at least
$s(3s^2-4s-7)>0$ for $s\ge5/2$.
Thus $u=v=P=Q=0$. The deficiencies vanish, so the mark total is
exactly $qn+a$. This proves \eqref{main}, including the rounding.

Now \eqref{pairs} and its transpose force all four sums of squares
to vanish. The degrees into the two column sets, also valid dually, are
\begin{equation}\label{blockdegrees}
\begin{array}{c|cc}
 &\text{heavy columns}&\text{light columns}\\ \hline
 \text{heavy row}&q+1-r&r\\
 \text{light row}&q-s^2&s^2
\end{array}
\end{equation}
There are $n-a>0$ light rows, so $s^2$ and hence $s=r-1-s^2$ are
integers. \hfill$\square$

For example $P(15)=63$ whereas $\lfloor W(15)\rfloor=64$.
When $r=s^2+s+1$ with $s$ integral, they give the same excess.

\newpage
\section{Recognising a deleted configuration}\label{completion}

A \emph{completion} embeds all marked cells in a plane of order $q$.
It preserves the old row and column labels and may add marks in old
cells. Uniqueness allows relabelling the new points and lines.

\subsection{A completion criterion}\label{criterion}
Let $q\ge2$ and $0\le r\le q+1$. Let $M$ be a rectangle-free square of
side $N-r$ with every degree equal to $q+1$ or $q$. Call the corresponding vertices
\emph{full} or \emph{ordinary}. For each ordinary row $i$, let $C_i$
consist of $i$ and all rows missing it. Put $W=J+qI-MM^{\mathsf T}$, where $J$ is the
all-ones matrix. The $i$th row of $W$ is the indicator of $C_i$.

\textbf{Criterion.}
\emph{Suppose the following three conditions hold.}
\begin{enumerate}
\item \emph{Every full row meets every other row and every ordinary
column contains a full row.}
\item \emph{There is at least one full column, and every full column
meets every other column.}
\item \emph{If $i,j$ are ordinary and $j\in C_i$, then $C_i=C_j$.}
\end{enumerate}
\emph{Then the array has a unique completion. No mark is added in an
old cell.}

\emph{Proof.}
Full columns cannot gain marks. A new mark in an ordinary column
would create a rectangle with the full row on that column.

Every full column contains precisely $r$ ordinary rows, since the
degrees of its $q+1$ rows, each reduced by one, sum to $N-r-1$.
For every ordinary row $i$ and every full column $j$ we have
\begin{equation}\label{partition}
 \bigl|\{x\in C_i:M_{xj}=1\}\bigr|=1.
\end{equation}
If $i$ lies on $j$, it is the unique such $x$. Otherwise the $q$
columns through $i$ meet $j$ in $q$ different rows, leaving one.

By conditions 1 and 3 the distinct sets $C_i$ partition the ordinary
rows. Counting on a full column gives exactly $r$ sets. Append their
indicators as the columns of $U$. Then $W=UU^{\mathsf T}$, so the
rows of $[\,M\ U\,]$ are sets of size $q+1$ that meet pairwise once.
These new columns are forced, since each ordinary row needs exactly
one new column and must meet every row it missed on that column.

It remains to add the missing rows. Regard the $N$ columns as points
and the $N-r$ completed rows as lines on them. For $q\ge15$, Metsch's
theorem \cite[Result~3.9]{DHS} embeds any family of at least $q^2+2$
lines of size $q+1$ on $N$ points in a plane of order $q$ if each pair
of lines meets at most once. Here every pair meets exactly once, which
lets us restore the lines uniquely for all $q\ge2$ with as few as $q^2$ lines.

\textit{Restoring lines.}
At most $q+1$ lines pass through each point, since each covers $q$
other points. Let $f_x$ be $q+1$ minus the degree of $x$. Counting incidences
and ordered pairs of lines gives
\[
 \sum_x f_x=r(q+1),\qquad \sum_x f_x^2=r(q+r).
\]
For $r>0$ the second sum is less than twice the first, so $f_x=1$
for some $x$. The $q$ lines through $x$ leave $q$ other points
uncovered. These points together with $x$ must form a new line.
Every line avoiding $x$ meets the $q$ lines through $x$ in distinct
points, so it meets the new line once. Repeat until $r=0$, when all
point pairs are covered. \hfill$\square$

\newpage
\subsection{Four deletions and subplanes}\label{subplane}
In Figure~\ref{fig:completion} each ordinary row has lost one line.
The other retained points on that line are exactly the rows it misses.
In the four-deletion construction in $\PG(2,7)$ the deleted lines
lose $3,2,2,2$ points, leaving groups of sizes $5,6,6,6$.
They account for all $\binom52+3\binom62=55$ missing row pairs.

\begin{figure}[!htb]
\centering
\includegraphics[width=\linewidth]{figures/completion.pdf}
\caption{Recovering four lines from $401$ marks. In (a) the dots form
the retained array and the squares complete it. Panel (b) restricts $W$
and $U$ to the $23$ ordinary rows. Each block gives one new column.}
\label{fig:completion}
\end{figure}

\textbf{Theorem 5.}
\emph{For $q\ge2$, every array attaining $U_4(q)$ completes uniquely
to a plane of order $q$. The deleted points and lines form a
\emph{near-pencil} consisting of three collinear points, a fourth point
off their line and the four lines determined by these points.
In particular $z(N-4)=U_4(q)$ if and only if a plane of order $q$ exists.}

\emph{For integral $s\ge2$, set $r=s^2+s+1$. If $s=2$ take $q\ge4$,
and if $s\ge3$ take $q\ge s(s+1)^2$. Then}
\[
 z(N-r)\le E=(q+1)(N-2r)+r(s+1).
\]
\emph{A plane of order $q$ containing a subplane of order $s$ gives
equality. Conversely, in these ranges with $q\ge8$, every array
attaining $E$ completes uniquely,
and the added points and lines form a subplane of order $s$.}

\textbf{Consequence for seven deletions.}
By Theorems~1 and~5, for every prime power $q\ge8$,
\[
 z(q^2+q-6)=
 \begin{cases}
 U_7(q) & \text{if a plane of order $q$ contains a Fano subplane},\\
 U_7(q)-1 & \text{otherwise}.
 \end{cases}
\]
In particular, for a prime $q\ge11$ the larger value would imply the
existence of a non-Desarguesian plane of prime order, by the coordinate
calculation in Section~\ref{geometry}. The proof does not decide which
value occurs for such $q$.

\newpage
\emph{Proof.}
\textit{Four deletions.}
Suppose $q\ge3$. Section~\ref{small} gives only full and ordinary
degrees. A full row meets
$q(q+1-r)+(q-1)r=n-1$ other rows, and likewise for full columns.
An ordinary row meets $q-2$ or $q-1$ full columns. In particular the
first two conditions hold, and $r=4\le q+1$.

Every $C_i$ has size at most $q-1$, since $i$ meets at least
$q(q-2)+(q-1)2=q^2-2$ other rows. Suppose $i,j$ are distinct ordinary
rows missing each other. If $x\in C_i\setminus C_j$, every full
column through $x$ must contain a member of $C_j\setminus C_i$ by
\eqref{partition}. These members are distinct since two rows meet
at most once. This requires at least $q-2$ members, but
$C_i\cap C_j$ contains both $i$ and $j$, leaving at most $q-3$.
This proves condition 3, so the criterion gives unique completion.

For $q=2$ the six marks in the $3\times3$ array form a triangle of
points and their joining lines. Indeed the pair bound forces every
degree to be two. No mark can be added in an old cell. The three
rows must gain distinct new columns since each pair already meets.
The fourth new column avoids all three rows. Now view the seven
columns as points. Each old column has defect one, so the first step
of the restoring lines argument gives a forced fourth row. Only
three rows remain to be added, and Section~\ref{criterion} applies.

In either case the deleted block has nine marks. The pair count
forces column degrees $3,2,2,2$. Each two-point line must contain
the point off the three-point line and a different point on it.
This gives exactly the construction of Section~\ref{geometry}.

\textit{Subplanes.}
The upper bounds are Theorems~1 and~4, and deleting a subplane
recovers $r(s+1)$ incidences. Now suppose $q\ge8$ and $E$ is attained. For $s\ge3$
we have the degrees in \eqref{blockdegrees}. We prove the same
statement for $s=2$ and $q\ge7$ in Section~\ref{sevenproof}.

Here $r\le q+1$. As for four deletions, conditions 1 and 2 follow
from the degrees. Every ordinary row meets $q-s^2$ full columns and
$s^2$ ordinary columns. Thus it meets $q(q-s^2)+(q-1)s^2=q^2-s^2$
other rows, giving $|C_i|=q-s$. Each full column meets $C_i$ once.

For distinct sets $C_i,C_j$ we have $|C_i\setminus C_j|\ge q-s^2$.
Indeed, take $x\in C_j\setminus C_i$. The full columns through $x$
give distinct members of $C_i\setminus C_j$ by \eqref{partition}. Moreover, if distinct ordinary rows $i$ and $j$
meet and $C_i\cap C_j\ne\varnothing$, they meet on an ordinary column,
since they both belong to $C_z$ for any $z$ in the intersection.
Take $x=j$ in the preceding argument. The full columns through $j$
cannot use $i$ itself, so $|C_i\cap C_j|\le s^2-s-1$.

Suppose now that $j\in C_i$ but $C_i\ne C_j$. Count pairs $(x,y)$ with
$x\in C_i\setminus C_j$ and $y\in C_x\setminus C_i$. There are at
least $(q-s^2)^2$ pairs, since $j\notin C_x$ gives $C_x\ne C_i$.
Yet $y$ meets $i$, and $x\in C_i\cap C_y$. Thus $y$ lies on one of
the $s^2$ ordinary columns through $i$, each containing $s^2-1$ other
ordinary rows. Each $y$ allows at most $s^2-s-1$ choices of $x$. Hence
\begin{equation}\label{twostep}
 (q-s^2)^2\le s^2(s^2-1)(s^2-s-1).
\end{equation}
For $s\ge3$ the left side exceeds $s^6$ and the right side is smaller.
For $s=2$ and $q\ge8$ this would give $16\le12$. This proves condition 3.

The criterion gives the completion. Each added line contains $q-s$
old points, hence $s+1$ new points. The dual argument gives the same
degree for every new point.
Two new points cannot share an old line, since every old defect is
at most one. Their unique joining line is new, proving the subplane
assertion. \hfill$\square$

In particular, for a prime power $s$ and $q=s^i$ with $i\ge4$,
the subfield plane in $\PG(2,q)$ proves equality. Both the order
and the number of deletions can tend to infinity.

\newpage
\subsection{Seven deletions at small orders}\label{sevenproof}
\textbf{Degrees at equality.}
Suppose $q\ge7$ and $U_7(q)$ is attained. Apply Section~\ref{counts}
with $r=7$, $w=21$, $s=2$. Then
\[
 a=(q-2)(q-4),\quad L=q-4,\quad B=0,\quad C=q-12.
\]
If $h\le a$, the first paragraph of the proof of Lemma~2 needs only
$C\le2L$. It gives $h=k=a$, degrees $q,q+1$, and $x_j=L-2$ on heavy
columns and $L$ or $L+1$ on light columns. Since
$(q+1)a=a(L-2)+(n-a)L$, we have $L$ throughout the light columns.
Transposing gives \eqref{blockdegrees}.

Suppose $u=h-a>0$. We retain two terms previously dropped. In a light
column put $\delta=q-d_j$ and $z=q-1-x_j$, so $0\le\delta\le z+1$.
In \eqref{overlap} we may subtract $\sum z\delta$ from the upper bound
on $2X$, by using $x_j\delta$ for the actual shortfall. Indeed the estimate
$(q-1)\delta$ overcounts the shortfall by exactly $z\delta$, and
the analogous correction for the transpose is nonnegative.
Also $\sum\delta\ge k-a$, since the total is exactly $qn+a$.
Both sums are over light columns.

Use the two tangents of Section~\ref{small}, with $b=L-p$ for $p=2,1$.
Keeping the light-column remainder in \eqref{integer} gives
\[
 0\ge F+p(2\gamma-b-L-1)(h-k)
      +\sum_{\rm light}\big((z-3)(z-2)+p z\delta\big).
\]
Each summand is at least $3\delta$ for $p=2$ and $\delta$ for $p=1$.
This is immediate for $z\ge2$, and follows from $\delta\le z+1$
for $z=-1,0,1$. Substitution gives, respectively,
\[
 0\ge u(2q-10-u)+(h-k),\qquad
 0\ge u(4q-16-u)-2a.
\]
Hence $u\ge2q-10$. On $[2q-10,2q-6]$ the second right side is at least
its common endpoint value $2((q-5)^2-3)>0$. Thus $u\ge2q-5$.

Taking $m=a+2q-3$, $j=q-3$ in \eqref{cut} gives an excess of
$2(2q-7)$, so $u\le2q-4$. Finally $b=q-5$, $L=q-3$ in Section~\ref{small}
give $0\ge F=u(4q-7-u)-2q^2-2q+12$. Its values at $2q-5$ and $2q-4$
are $2(q^2-8q+11)$ and $2(q-6)(q-2)$, both positive. This proves the
degree assertion.

\textbf{The exception at $q=7$.}
Here \eqref{twostep} reduces to $9\le12$. In fact
\[
 z(50)=365
\]
with an extremal array admitting no completion. Take the adjacency
matrix of the Hoffman--Singleton graph, a $7$-regular graph on $50$
vertices of girth five with an independent set of size $15$
\cite[Corollary~19]{Hafner}. Mark the diagonal at these $15$ vertices.
Two nonadjacent vertices have at most one common neighbour. Adjacent
ones have none, and at most one gets a diagonal mark. Thus the array is
rectangle-free with $50\cdot7+15=365=U_7(7)$ marks.

No completion could add marks in old cells, by extremality. Among the
$35$ ordinary vertices the average degree is $(35-15)7/35=4$.
Take an ordinary vertex with two ordinary neighbours. Its row misses both
their rows, so all three would need the same new column. But the two
neighbours already meet in the original vertex's column. \hfill$\square$

\newpage
\section{Bipartite Ramsey numbers}
Let $b_q(2)$ be the least side forcing a monochromatic rectangle in
every $q$-colouring of a square array. Equivalently, it is the diagonal
$q$-colour bipartite Ramsey number of $C_4$. Dybizbański, Dzido and
Radziszowski \cite[Theorem~8]{DDR} proved $b_q(2)\le q^2+q-2$ for
$q\ge5$. We obtain a saving of order $q^{2/3}$.

\textbf{Corollary 6.} \emph{For every integer $q\ge7$, let}
\[
 d(q)=\max\{d\in\mathbb Z_{\ge0}:d^3+qd<q^2\}.
\]
\emph{Then}
\begin{equation}
 b_q(2)\le q^2+q-d(q)\le q^2+q-
 \left\lfloor q^{2/3}-\tfrac13 q^{1/3}\right\rfloor .\label{ramsey}
\end{equation}

\emph{Proof.} A colouring without a monochromatic rectangle requires
$n^2\le qz(n)$. Set $r=d(q)+1$, $n=N-r$, and take $s$ and $w$ as
in Section~\ref{uniform}. As $r-1=s(s+1)$,
\[
 q^2-q(r-1)-(r-1)^3=(q-s(s+1)^2)(q+s^2(s+1)).
\]
Thus $q>s(s+1)^2$. For $q\ge32$ we have $r\ge10$, so Theorem~4 gives
\[
 n^2-qz(n)\ge q(q+1-w)+(r-1)^2=(q-s)(q-s(s+1)^2)>0 .
\]
For $7\le q<32$ we have $4\le r\le9$. The third row below gives
a sufficient threshold for each $r$. It never exceeds the first $q$
at which \eqref{ramsey} calls for that value of $r$.
\begin{center}
\begin{tabular}{l|rrrrrr}
$r$ & 4 & 5 & 6 & 7 & 8 & 9\\
\midrule
Excess bound $w'$ & 9 & 12 & 16 & 21 & 25 & 29\\
$q_0$ & 7 & 10 & 14 & 19 & 22 & 26\\
First $q$ with $d(q)\ge r-1$ & 7 & 11 & 14 & 19 & 23 & 27
\end{tabular}
\end{center}
Indeed Theorem~1 and Section~\ref{variable} give
$z(N-r)\le(q+1)(N-2r)+w'$ in the respective ranges.
In each case $q(q+1-w')+(r-1)^2>0$ for $q\ge q_0$.

For $x=q^{1/3}$ and $y=x^2-x/3$ we have $q^2-qy-y^3=q/27>0$.
Hence $d(q)\ge\lfloor y\rfloor$, proving the second estimate. \hfill$\square$

For example, $z(53)=401$ and $z(69)=594$. Seven colours cover at most
$2807$ of $2809$ cells in the first case, and eight cover at most
$4752$ of $4761$ cells in the second. At $q=512$ the saving below
$q^2+q$ is $d(512)=61$.

\subsection*{The limitation of the colour-class argument}
\textbf{Proposition 7.} \emph{For every prime power $s$ and $q=s^3$,}
\[
 qz(m)>m^2\qquad(1\le m\le q^2+q-q^{2/3}).
\]
\emph{Thus the test $qz(m)<m^2$ cannot yield the full saving
$q^{2/3}$ below $q^2+q$ at these orders.}

\emph{Proof.} In the subfield plane $\PG(2,s)$ take $s-1$ points
on a line and one off it, together with the line and the $s-1$ joins
to the last point. Their complements in the subplane have $r=s^2+1$
points and $r$ lines, with
\[
 w=(s+1)(s^2+s+1-2s)+3(s-1)=q+3s-2
\]
incidences. Delete this $r\times r$ block from $\PG(2,q)$. At $n=N-r$
the remaining $e=(q+1)(N-2r)+w$ incidences satisfy
$n^2-qe=q(3-2s)<0$.
For $1\le m\le n$, selecting $m$ rows and $m$ columns uniformly
and independently gives expected size $em^2/n^2>m^2/q$.
Thus $qz(m)>m^2$. \hfill$\square$

A single dense set need not extend to a colouring, so this gives no lower
bound on $b_q(2)$.

\paragraph{Two nested subplanes.}
For a prime power $v$ put
\[
 q=v^6,\quad \ell=\lfloor(v-1)/2\rfloor,\quad d=v^4-\ell,\quad n=q^2+q-d .
\]
We can strengthen Proposition~7 to $qz(m)>m^2$ for every $1\le m\le n$.

Indeed, in $\PG(2,v)\subset\PG(2,v^2)\subset\PG(2,q)$ start with a
near-pencil of $v+1-\ell$ points and as many lines, with $3(v-\ell)$
incidences. Take its complement in the first plane, then the complement
of the resulting block in the second. The successive side lengths are
$v^2+\ell$ and $d+1$. Applying the deletion formula twice gives
\[
 w=q+v^3+v-\ell(2v^2-2v+3)>q+v^2+1
\]
incidences, since $2\ell\le v-1$. Deleting this block in the largest
plane gives $n^2-q((q+1)(N-2d-2)+w)=d^2-q(w-q-1)<0$.
Now apply the averaging argument of Proposition~7.

\paragraph{How much room remains?}
At $q=s^3$ we have $d(q)=s^2-\lceil s/3\rceil$. Indeed, passing
from $y=s^2-s/3$ to the next strictly larger integer increases $y^3+qy$
by at least $q/3$, exceeding the slack $q/27$. Thus for prime powers
$s$ the best saving below $q^2+q$ obtainable from $qz(m)<m^2$
lies between $s^2-\lceil s/3\rceil$ and $s^2-1$. For $s=v^2$ the
upper endpoint falls to $s^2-1-\lfloor(v-1)/2\rfloor$. Can one
determine the second term in the best saving from this test?

\paragraph{Related work.}
The companion paper \emph{Completing rectangle-free arrays to projective
planes} extends the criterion of Section~\ref{criterion} to rectangular
arrays where some degrees can fall below $q$. It uses the same blocks to
construct arrays that admit no completion.

\paragraph{Formal verification.}
The Lean 4.37.0 formalisation proves the main bounds and equality results,
including the two examples in Appendix~\ref{fifty}. The classification
up to permutations uses the plane and graph results of
\cite{Pierce,HS,Brouwer} as hypotheses. The count of labelled arrays is
given here. See \url{https://github.com/jasondavies/zarankiewicz-ramsey}
(revision~\href{https://github.com/jasondavies/zarankiewicz-ramsey/blob/3ae07d1efc959753880c901324a879ab60dd5b82/README.md}{\texttt{3ae07d1e}}).

\paragraph{Use of AI.}
Jason Davies initiated and directed the investigation. OpenAI's Codex
assisted with the mathematics, the Lean proofs and the preparation
and revision of this manuscript.

\appendix
\section{The two extremal arrays of side 50}\label{fifty}
\textbf{Proposition.}
\emph{Up to independent row and column permutations there are exactly
two rectangle-free $50\times50$ arrays with $365$ marks. Neither admits
a completion, and they remain inequivalent under transposition.
With fixed row and column labels there are $(50!)^2/315$ such arrays.}

\emph{Proof.}
\textit{Recovering the graph.}
By Section~\ref{sevenproof} and \eqref{blockdegrees} the $15$ full
rows and $15$ full columns are matched by their marks. Identify each
matched pair. Join two of the $35$ ordinary rows in a graph $G$ if
they miss each other. Each closed neighbourhood $C_i$ has size five.
By Section~\ref{subplane}, distinct neighbourhoods intersect in at
most two vertices, and nonadjacent vertices with a common neighbour
meet on an ordinary column and have just one common neighbour.

A triangle forces an isolated $K_5$. Its three closed neighbourhoods
coincide, and all five members have the triangle in their closed
neighbourhoods. If every component were a $K_5$, the criterion of
Section~\ref{criterion} and the last step of Theorem~5 would give a
plane of order seven containing a Fano subplane, contrary to
Pierce~\cite{Pierce}. Take a vertex $x$ outside such components.
Its $4\cdot3=12$ paths of length two without backtracking have
distinct endpoints. These exhaust its twelve meetings with ordinary
rows on ordinary columns. Thus any $K_5$ would have to meet $x$ on
its three full columns, each of which meets that $K_5$ just once by
\eqref{partition}. Hence $G$ has no triangles. A completion is now
impossible by the same three-row argument as in Section~\ref{sevenproof}.

\newpage
Adjoin the $15$ full columns as independent vertices, each adjacent
to its incident ordinary rows. The resulting $7$-regular graph has
diameter two. Two ordinary rows that meet either share a full column
or are at distance two in $G$ by the count above. Two full columns
meet on an ordinary row, and each meets every $C_i$ once. With
$50=7^2+1$ vertices this is the Hoffman--Singleton graph~\cite{HS}.

We use three properties of this graph~\cite{Brouwer}. Its independent
sets of size $15$ form one orbit. The complement of such a set induces
the graph of disjoint triples of a seven-element set $U$, with full
automorphism group $S_7$. The stabiliser of the independent set is
$A_7$. It acts faithfully on the triples, since the full columns have
distinct neighbourhoods. It therefore induces all even permutations
of $U$.

\textit{Recovering the ordinary columns.}
Two distinct triples meet on an ordinary column precisely when they
have a common neighbour in $G$, that is, when they share two elements.
Thus each ordinary column gives a $K_4$ on its four ordinary rows.
These cliques partition the edges of the Johnson graph $J(7,3)$.
The other three marks of the column are forced. Its four triples lie on twelve distinct full
columns, so it must meet the remaining three at their matched full rows.

A clique of size four consists either of all four triples in a four-set
(a \emph{top}), or of four of the five triples through a pair (a
\emph{star}). For instance, given $123,124$, a further triple is
$12x$ with $x\notin\{1,2,3,4\}$ or one of $134,234$. The two types
cannot mix. Taking all tops gives the array of Section~\ref{sevenproof},
with a top labelled by its complementary triple.

Suppose a star on $P$ omits $z\in U\setminus P$. No two stars can use
the same pair, since they would share an edge. The six four-sets
containing $P$ and avoiding $z$ have lost their tops. Conversely, for
an absent top on $D$ and a pair $Q\subset D$, the edge between the two
triples of $D$ containing $Q$ must belong to a star on $Q$.
If $Q$ meets $P$ in one element and avoids $z$, the three absent tops
on $P\cup Q\cup\{x\}$, for $x\notin P\cup Q\cup\{z\}$, force the star
on $Q$ to use every element outside $Q$ except $z$.
A pair disjoint from $P$ is reached through a pair meeting both.
This gives all $15$ stars on pairs avoiding $z$. Every four-set
containing $z$ retains its top, since the edge corresponding to a pair
avoiding $z$ in it cannot be covered by that pair's star. This leaves
just one further possibility up to the alternating group.

\textit{Realising the second array.}
In the first array change only the ordinary part of each column
labelled $T=P\cup\{z\}$, replacing its top by the star on $P$ omitting
$z$. These stars partition the edges whose two triples avoid $z$,
according to their common pair. Thus meetings between ordinary rows
are preserved. The full rows are unchanged.
For a mixed pair of rows it suffices to consider an ordinary row $X$
avoiding $z$, since other rows are unchanged. Its ordinary columns
have labels $U\setminus(X\cup\{z\})$ and $P\cup\{z\}$ for the three
pairs $P\subset X$. Any two of these four labels, or one of them and
$X$, are disjoint or share two elements. Hence no two lie on a common
full column in the recovered graph, ruling out a repeated meeting
with a full row.

The four ordinary rows on a column form a top if and only if they
are precisely the rows missed by some ordinary row. This gives $35$
such columns in the first array and $20$ in the second. The first array
is symmetric, so transposition cannot identify the two classes.

\textit{Counting labelled arrays.}
Every automorphism preserving the two sides acts on the recovered
graph and preserves the independent set. Conversely, such a graph
automorphism extends uniquely whenever it preserves the partition
into cliques, since each clique determines its column. All of $A_7$
preserves the first partition. The second has stabiliser $A_6$, since
$z$ is the unique element missed by all the star centres.
Thus the number of labelled arrays is
\[
 (50!)^2\left(\frac1{2520}+\frac1{360}\right)=\frac{(50!)^2}{315}.
 \qquad\square
\]


\begin{thebibliography}{99}\small\setlength{\itemsep}{2pt}
\bibitem{Brouwer} A.~E.~Brouwer,
\href{https://aeb.win.tue.nl/drg/graphs/Hoffman-Singleton.html}{Hoffman--Singleton graph},
\emph{Subgraphs}, part~(b).
\bibitem{Cheng} M.~Cheng, H.-L.~Fu, J.~Jiang, Y.-H.~Lo and Y.~Miao,
\href{https://doi.org/10.1007/s10623-013-9849-9}{New bounds on $\overline{2}$-separable codes of length 2},
Designs, Codes and Cryptography \textbf{74} (2015), 31--40.
\bibitem{CRWR} A.~F.~Collins, A.~W.~N.~Riasanovsky, J.~C.~Wallace and
S.~P.~Radziszowski, \href{https://arxiv.org/pdf/1604.01257\#page=12}{Zarankiewicz numbers and bipartite Ramsey numbers},
Journal of Algorithms and Computation \textbf{47} (2016), 63--78.
\bibitem{DHS} G.~Damásdi, T.~Héger and T.~Szőnyi,
\href{https://real.mtak.hu/13977/1/DHSzFIN.pdf}{The Zarankiewicz problem, cages, and geometries},
Ann. Univ. Sci. Budapest. Eötvös Sect. Math. \textbf{56} (2013), 3--37.
\bibitem{DDR} J.~Dybizbański, T.~Dzido and S.~Radziszowski,
\href{https://www.cs.rit.edu/~spr/PUBL/zr14.pdf\#page=7}{On some Zarankiewicz numbers and bipartite Ramsey numbers for quadrilateral},
Ars Combinatoria \textbf{119} (2015), 275--287.
\bibitem{Hafner} P.~R.~Hafner,
\href{https://doi.org/10.37236/1830}{On the graphs of Hoffman--Singleton and Higman--Sims},
Electronic Journal of Combinatorics \textbf{11} (2004), \#R77.
\bibitem{HS} A.~J.~Hoffman and R.~R.~Singleton,
\href{https://doi.org/10.1147/rd.45.0497}{On Moore graphs with diameters 2 and 3},
IBM Journal of Research and Development \textbf{4} (1960), 497--504.
\bibitem{Neumann} H.~Neumann,
\href{https://doi.org/10.1007/BF01899210}{On some finite non-desarguesian planes},
Archiv der Mathematik \textbf{6} (1954), 36--40.
\bibitem{Pierce} W.~A.~Pierce,
\href{https://doi.org/10.1090/S0002-9939-1953-0058985-2}{The impossibility of Fano's configuration in a projective plane with eight points per line},
Proceedings of the American Mathematical Society \textbf{4} (1953), 908--912.
\bibitem{RR} A.~J.~Rahilly,
\href{https://doi.org/10.1017/S1446788700014282}{The existence of Fano subplanes in generalized Hall planes},
Journal of the Australian Mathematical Society \textbf{16} (1973), 234--238.
\end{thebibliography}
\end{document}